\newcommand*{\AuthorName}{Etsuo Kato}

\newcommand*{\RevisionDate}{24 December 2026}
\documentclass[11pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=27mm,bottom=25mm,headheight=23pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,booktabs,enumitem,fancyhdr,xcolor}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\definecolor{ink}{HTML}{162F43}
\definecolor{teal}{HTML}{00635E}
\definecolor{slate}{HTML}{435C6F}
\usepackage[unicode,colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={Linear relations associated with integer tetration: Polynomial independence and algebraic rigidity},
 pdfauthor={\AuthorName}]{hyperref}

\usepackage{bookmark}
\renewcommand{\headrule}{\hbox to\headwidth{\color{slate}\leaders\hrule height .35pt\hfill}}
\setlist[enumerate]{leftmargin=2.2em,topsep=3pt,itemsep=2pt,parsep=0pt}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-2.2ex plus -.4ex}{1.2ex}{\sffamily\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-1.7ex plus -.4ex}{.7ex}{\sffamily\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{paper}{8pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{teal}}{.}{.55em}%
 {\thmname{#1}\thmnumber{ #2}\thmnote{ \textnormal{\sffamily(#3)}}}
\theoremstyle{paper}
\newtheorem{main}{Theorem}

\newtheorem{cor}[main]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathcal D}
\newcommand{\Alg}{\mathcal A}
\newcommand{\dd}{\mathrm d}

\newcommand{\term}[1]{\textsf{\textbf{\color{teal}#1}}}
\AtBeginDocument{\lefthyphenmin=2 \righthyphenmin=3 \hyphenpenalty=600 }
\begin{document}
\begin{center}
{\sffamily\small\color{teal}Preprint v1.0.0\quad\textperiodcentered\quad \RevisionDate\quad\textperiodcentered\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\vspace{8pt}
{\sffamily\bfseries\color{ink}\fontsize{20}{24}\selectfont
Linear relations associated with\\integer tetration\par}
\vspace{5pt}
{\sffamily\large\color{teal}Polynomial independence and algebraic rigidity\par}
\vspace{7pt}{\large\AuthorName\par}
\end{center}
\begin{quote}\small
\noindent\term{Abstract.}
Each pair of positive integer heights of tetration determines a coordinate
$z_{ij}=1-w_j/w_i$ and a weight $\omega_{ij}=w_i z_{ij}'$, where the $w_i$
are normalized coefficients of the height vector fields. We classify all
finite real linear relations among $f(z_{ij})/\omega_{ij}^{p}$ for positive
integer exponents $p$ and algebraic meromorphic germs $f$. After combining terms
with the same pair and exponent in any such relation, we find that every
coefficient is rational and only the pairs $(1,2)$ and $(2,3)$ can occur.
Their common values form $XY\R[X,Y]$ in two explicit algebraically independent
functions of the base. Consequently the kernel has dimension $P^2$ for
$1\le p\le P$ and heights $1,\ldots,N$ with $N\ge3$. Polynomial coefficients
give a trivial kernel even with no uniform degree bound. For positive rational exponents we obtain a basis of the kernel
indexed by pairs of positive rationals. In this larger family, rational
coefficients select exactly the integer indices. A logarithmic example
shows where the original classification fails beyond algebraic germs.
\end{quote}
\noindent{\small\term{Keywords.} Tetration, algebraic functions, linear independence,
functional equations, vector fields.}

\section{Introduction}
A question about two vector fields leads to a question about an entire
family of function spaces. For a smooth interpolation of tetration, the
fields at positive integer heights have the form $v w_i\,\partial_x$.
The function $v$ depends on the interpolation, whereas the $w_i$ depend
only on the integer towers. Under the hypotheses of \cite[Theorem~2]{Kato},
two heights $i<j$ generate a finite-dimensional Lie algebra precisely when
\[
 v^2=\frac{P(z_{ij})}{(w_i z_{ij}')^2},
 \qquad z_{ij}=1-\frac{w_j}{w_i},\qquad \deg P\le 2 .
\]
The three-dimensional spaces on the right have pairwise trivial
intersections \cite[Proposition~6.1]{Kato}. Pairwise separation alone
leaves open whether three or more spaces can contribute to a relation.
For instance, three distinct lines through the origin in a plane meet
pairwise only at zero.

We prove that the whole family forms a direct sum. This remains true
when the polynomial degrees are unrestricted and different positive
denominator exponents occur together. A different phenomenon appears for
rational functions. Already at exponent one we have
\begin{equation}\label{example}
 \frac{z_{12}^2}{q(z_{12})\,\omega_{12}}
 =\frac{z_{23}(1-z_{23})}{\omega_{23}}=-XY,
 \qquad q(t)=1+t-t^2,\quad \omega_{ij}=w_i z_{ij}' .
\end{equation}
Here $X$ and $Y$ are defined in \eqref{xy}. Squaring \eqref{example}
gives the obstruction at exponent two relevant to the Lie algebra criterion.

To see why these pairs interact, write $t=z_{12}$ and $u=z_{23}$.
The tower formulas in Section~\ref{bottom} give
\[
 X=\frac{1-u}{u},\qquad Y=\frac{t^2}{(1-t)q(t)},\qquad
 -\omega_{12}^{-1}=\frac{X}{1-t},\qquad
 -\omega_{23}^{-1}=\frac{Y}{u^2}.
\]
Each reciprocal weight contributes a factor depending on the other
pair's coordinate. Thus $X^rY^s$ can be produced at exponent $r$ on
one side and exponent $s$ on the other. Our main result shows that
these monomials exhaust the common values and that no other pair
contributes, even with algebraic coefficients.

Two hypotheses govern this rigidity. First, the exponents are integers.
If we allow positive rational exponents, algebraic coefficients produce
fractional powers of $X$ and $Y$, whereas rational coefficients still
produce only integer powers in a common value. Second, the coefficients
are algebraic. Keeping the exponent fixed at one, we can enlarge the
one-dimensional space of common values to an infinite-dimensional space
by adjoining one specific logarithm in each of the two coordinates.
The heights remain positive integers throughout.

\subsection{Background and approach}
Pow's formula for the base derivative of a finite tower
\cite[Section~3.2]{Pow} underlies the normalization used in \cite{Kato}.
We give a short derivation of the identities needed here. The algebraic
independence in \cite[Proposition~4.1]{Kato} lets us replace a one-variable
identity by an identity over a rational function field of several variables.
This step makes divisors available even when they have no points on the
real curve traced by the base.

In the theory of abelian functional equations one studies sums of
one-variable functions evaluated on prescribed maps, as in Pirio's work
on planar webs \cite{Pirio}. Here the summands carry weights, and the
number of independent tower variables grows with the largest height.
After eliminating the higher heights we obtain a question reminiscent of
the separate polynomiality theorem of Carroll \cite{Carroll} and its
generalizations by Kiss and Laczkovich \cite{Kiss}. The two representations in our problem
are identities in a field of algebraic functions. Formal differentiation
will supply a direct proof without choosing simultaneous analytic branches
on a product domain.

Sections~\ref{towers} and~\ref{tri} establish the tower identities.
Sections~\ref{tools} and~\ref{elim} separate the higher pairs.
Section~\ref{bottom} identifies the remaining relations, and
Section~\ref{applications} returns to the vector fields.
Sections~\ref{rationalpowers} and~\ref{log} examine rational exponents
and logarithmic coefficients, respectively.

\section{Main results}
Let $I\subset(1,\infty)$ be a nonempty open interval and fix $x_0\in I$.
With $L=\log x$, put
\begin{equation}\label{def}
 T_1=x,\quad T_{n+1}=\exp(LT_n),\qquad
 a_0=1,\quad a_n=\frac{1}{L^n\prod_{k=1}^{n-1}T_k}\quad(n\ge1).
\end{equation}
The empty product is one. Define
\begin{equation}\label{coords}
 S_n=\sum_{k=0}^{n-1}a_k,\qquad w_n=S_n^{-1},\qquad
 z_{ij}=1-\frac{S_i}{S_j},\qquad \omega_{ij}=w_i z_{ij}'\quad(i<j).
\end{equation}
All heights are positive integers. We have $0<z_{ij}<1$ and
$\omega_{ij}<0$ by Section~\ref{tri}.

For $b\in\R$ let $\Alg_b$ be the field of real meromorphic germs at $b$
algebraic over $\R(t)$. Here a real meromorphic germ is a quotient of real
analytic germs with nonzero denominator germ. This convention allows poles
and requires a single meromorphic branch at the marked point. Set
$b_{ij}=z_{ij}(x_0)$. Substitution $t=z_{ij}(x)$ is injective on
$\Alg_{b_{ij}}$ by local invertibility. Consider the real linear map
\begin{equation}\label{map}
 \Phi:\bigoplus_{i<j,\ p\ge1}\Alg_{b_{ij}}\longrightarrow
 \mathcal M_{x_0},\qquad
 f\longmapsto \sum_{i<j,\ p\ge1}\frac{f_{ij,p}(z_{ij})}{\omega_{ij}^p},
\end{equation}
where $\mathcal M_{x_0}$ denotes the field of real meromorphic germs at $x_0$.
Only finitely many components are nonzero. Write $\Phi_{\rm rat}$ and
$\Phi_{\rm pol}$ for the restrictions to $\R(t)$ and $\R[t]$ in each slot.

With $q$ as in \eqref{example}, for positive integers $r,s$ set
\begin{equation}\label{ab}
 A_{rs}(t)=\frac{t^{2s}(1-t)^{r-s}}{q(t)^s},
 \qquad B_{rs}(t)=t^{2s-r}(1-t)^r.
\end{equation}
Let $e_{rs}$ have entries $A_{rs}$ at $(1,2,r)$ and
$-(-1)^{r-s}B_{rs}$ at $(2,3,s)$, with every other entry zero.

\begin{main}[Classification and automatic rationality]\label{A}
At every $x_0>1$ one has, as real vector spaces,
\[
 \ker\Phi=\ker\Phi_{\rm rat}=
 \bigoplus_{r,s\ge1}\R e_{rs}.
\]
The images of the two individual pairs $(1,2)$ and $(2,3)$, each with
all positive exponents, intersect in $XY\R[X,Y]$, where
\begin{equation}\label{xy}
 X=xL(L+1),\qquad Y=\frac{L+1}{L(L^2+3L+1)} .
\end{equation}
The functions $X,Y$ are algebraically independent over $\R$.
\end{main}

\begin{main}[Polynomial independence]\label{B}
The kernel of $\Phi_{\rm pol}$ is zero. Equivalently, the family
\[
 \left\{\frac{z_{ij}^{\,k}}{\omega_{ij}^p}:
 1\le i<j,\ p\ge1,\ k\ge0\right\}
\]
is linearly independent over $\R$, both as germs and on any such $I$.
More strongly, fix either root $\xi=(1\pm\sqrt5)/2$ of $q$. The kernel
is still zero if only the $(1,2,p)$ slots are restricted to rational
functions regular at $\xi$ and all other slots allow arbitrary
algebraic meromorphic germs.
\end{main}

\begin{cor}[Finite truncations]\label{C}
For $1\le i<j\le N$ and $1\le p\le P$, the algebraic and rational
kernels have dimension $P^2$ if $N\ge3$ and zero otherwise. The polynomial
image with degrees at most $m\ge0$ has dimension
$(m+1)P\binom N2$.
\end{cor}

For a fixed exponent $p$ the sole relation up to scale is $e_{pp}$ when
$N\ge3$. In particular, \eqref{example} represents $e_{11}$ and its square gives $e_{22}$. For $P=2$ the mixed relations $e_{12}$ and $e_{21}$
are independent of $e_{11}$ and $e_{22}$. For instance, $e_{21}$ reads
\[
 \frac{z_{12}^2(1-z_{12})}{q(z_{12})\omega_{12}^2}
 +\frac{(1-z_{23})^2}{\omega_{23}}=0 .
\]
The plus sign reflects the opposite parity of the two exponents.

\subsection{Comparison of exponent sets}
Table~\ref{comparison} summarizes Theorems~\ref{A}, \ref{B} and~\ref{E}.
Each entry lists the indices $(r,s)$ of a basis of the kernel, with
$r$ the exponent at $(1,2)$ and $s$ the exponent at $(2,3)$.
The empty set denotes a zero kernel. For rational exponents we use
the positive weight $-\omega_{ij}$ as in Section~\ref{rationalpowers}.
At integer exponents this changes only the signs of individual slots.

\begin{table}[ht]
\centering\small
\caption{Basis indices for relations among all positive integer heights.}
\label{comparison}
\medskip
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Coefficient class & $p\in\mathbb Z_{>0}$ & $p\in\mathbb Q_{>0}$\\
\midrule
Polynomial & $\varnothing$ & $\varnothing$\\
Rational & $(\mathbb Z_{>0})^2$ & $(\mathbb Z_{>0})^2$\\
Algebraic meromorphic & $(\mathbb Z_{>0})^2$ & $(\mathbb Q_{>0})^2$\\
\bottomrule
\end{tabular*}
\end{table}

\section{Integer towers and algebraic independence}\label{towers}
\begin{prop}\label{ind}
The germs $a_1,a_2,\ldots$ are algebraically independent over $\C$ after
complexification at any $x_0>1$.
\end{prop}
\begin{proof}
The result is equivalent to the independence of $w_2,w_3,\ldots$ in
\cite[Proposition~4.1]{Kato}, since $a_n=w_{n+1}^{-1}-w_n^{-1}$. We give
a proof to specify the role of the germ. For each fixed integer $M\ge1$,
\[
 \frac{a_{n+1}}{a_n^M}=\frac{a_n^{1-M}}{LT_n}\longrightarrow0
 \qquad(x\to\infty).
\]
For $n=1$ this is $L^{M-2}e^{-L}$. For $n\ge2$ and $L\ge1$, the towers
increase with height, so the quotient is at most
$(LT_{n-1})^{n(M-1)}e^{-LT_{n-1}}/L$.
In a finite polynomial choose the monomial with lexicographically least
exponent vector read from the highest index down. Divide by this monomial.
At the largest index $k$ of disagreement each other monomial contributes
at least one extra factor $a_k$. If $k>1$, all negative powers at lower
indices are bounded together by $a_{k-1}^{-M}$ for some fixed $M$ once
$x$ is large. For $k=1$ use $a_1\to0$. Thus only the chosen coefficient
survives in the limit. A polynomial identity of germs would extend to all
$x>1$ by real analyticity and contradict this limit.
\end{proof}

For a relation of maximum height $N\ge3$ we work over
$\C(a_1,\ldots,a_{N-1})$. In particular $L=1/a_1$ and $xL=a_1/a_2$.
The finitely many substituted coefficients lie in a common finite algebraic
extension inside the complex meromorphic germ field. We may perform field
operations in an algebraic closure of that extension. No continuation
of the coefficient germs to infinity is required.

\section{Triangular differentiation}\label{tri}
Write $\D=xL\,\dd/\dd x$ and define
\[
 c_0=0,\qquad c_n=n+\sum_{k=1}^{n-1}\frac{S_k}{a_k},\qquad
 M_n=\sum_{k=0}^{n-1}c_k a_k,\qquad
 \beta_n=\frac{M_n}{S_n},\qquad \Delta_n=c_n S_n-M_n .
\]
In particular $c_n$ involves only variables of index less than $n$.
\begin{lemma}\label{diff}
For $n\ge1$,
\begin{align}
 \D\log T_n&=S_n/a_n,& \D a_n&=-c_n a_n,\label{diff1}\\
 c_n-c_{n-1}&=S_n/a_{n-1},&
 \Delta_1&=1,\qquad
 \Delta_n=\Delta_{n-1}+S_n^2/a_{n-1}\quad(n\ge2).\label{diff2}
\end{align}
Moreover $\beta_i<\beta_j$ for $i<j$, and
\begin{equation}\label{wt}
 w_i\D z_{ij}=\frac{\beta_i-\beta_j}{S_j},
 \qquad
 \omega_{ij}^{-1}=-\frac{xL S_j^2}{M_j-\beta_i S_j}.
\end{equation}
\end{lemma}
\begin{proof}
The first formula holds for $T_1=x$. Differentiating $LT_n$ gives
$LT_n(1+S_n/a_n)=S_{n+1}/a_{n+1}$, which proves the induction step.
Logarithmic differentiation of \eqref{def} gives the second formula.
Subtracting successive $c_n$ gives \eqref{diff2} for $c_n$, including
$n=1$. Since $M_n=M_{n-1}+c_{n-1}a_{n-1}$, the increment of $\Delta_n$
is $(c_n-c_{n-1})S_n$.

For positive values of the variables the $c_k$ strictly increase.
The weighted mean $\beta_n$ is less than $c_n$, so adjoining $c_n$
with weight $a_n$ strictly increases the mean. Finally $\D S_n=-M_n$.
Differentiating $1-S_i/S_j$ proves \eqref{wt}.
\end{proof}
The inequalities concerning $c_n$ and $\beta_n$ hold for arbitrary
positive specializations of the independent variables. We will use
this freedom to test whether rational functions are constant.

\section{Separation by prime divisors}\label{tools}
We record two algebraic facts. The first allows us to compare pole orders
of rational weights even when their multipliers are algebraic functions.
The second distinguishes coefficients that depend on different variables.

\begin{lemma}[Units after adjoining algebraic functions]\label{unit}
Let $K$ contain $\C$, let $t$ be transcendental over $K$, and let
$R=K[t]_{(\pi)}$ for an irreducible polynomial $\pi\in K[t]$.
Suppose each of finitely many nonzero elements $h_\nu$ in a common
extension of $K(t)$ is algebraic over some subfield of $R$, possibly
different for each $\nu$. Then a sum
\[
 \sum_\nu b_\nu h_\nu,\qquad b_\nu\in K(t)^\times,
\]
cannot vanish if the minimum of $\operatorname{ord}_\pi b_\nu$ occurs
exactly once. In particular, the subfield may be $\C(z)$ whenever
$z\in R$ has residue transcendental over $\C$.
\end{lemma}
\begin{proof}
A nonzero polynomial in such a $z$ with complex coefficients has
nonzero residue and is a unit, proving the last assertion. Both $h_\nu$
and $h_\nu^{-1}$ satisfy monic equations over their subfield. Thus
$B=R[h_\nu,h_\nu^{-1}:\text{all }\nu]$ is integral over $R$
\cite[Section~10.36]{Stacks}. The ideal $\pi B$ is proper. Otherwise
$1/\pi$ would be integral over $R$, and multiplying a monic equation of
degree $d$ by $\pi^d$ would give $1\in\pi R$. Divide the sum by the
minimum power of $\pi$ and reduce modulo $\pi B$. Exactly one term
survives, and that term is a unit in the nonzero quotient.
\end{proof}

\begin{lemma}[Formal derivatives]\label{formal}
A derivation on a field of characteristic zero extends uniquely to any
algebraic extension. If $h$ is algebraic over $\C(t)$ and
$\partial_t^{d+1}h=0$ for $d\ge0$, where $\partial_t$ is the usual
formal derivative, then $h\in\C[t]$ and $\deg h\le d$ for $h\ne0$.
\end{lemma}
\begin{proof}
For an algebraic element $h$ with monic minimal polynomial $F$, the
extension of a derivation $\delta$ must satisfy
\[
 \delta h=-\frac{(\delta F)(h)}{F'(h)},
\]
where $\delta F$ differentiates only the coefficients. Separability makes
the denominator nonzero. This prescription respects the relation $F(h)=0$
and hence defines a derivation on the simple extension. Iteration and
uniqueness give the general assertion, as in \cite[Appendix~B]{Conrad}.
In particular, the derivative of an element algebraic over a field of
constants is zero.

If $\partial_t h=0$, then $(\partial_t F)(h)=0$ with $F$ taken over
$\C(t)$. Monicity gives $\deg(\partial_t F)<\deg F$ unless the derivative
is zero, so minimality forces all coefficients to be constant. Thus
$h\in\C$. For $d>0$, $\partial_t^d h$ is algebraic over $\C(t)$ by the
displayed formula and is constant, say $c$. Subtract $ct^d/d!$ and
apply induction.
\end{proof}

We use formal partial derivatives only after passing to independent
variables. These derivations need not agree with differentiation along
the original real curve.

\section{Elimination of higher heights}\label{elim}
Consider a finite relation $\Phi(f)=0$ with maximum height $N=n+1\ge3$.
Drop all zero components. Write
\[
 K=\C(a_1,\ldots,a_{n-1}),\quad W=S_{n+1}=S_n+a_n,\qquad
 \tau_i=\frac{\Delta_n}{c_n-\beta_i}\quad(1\le i\le n).
\]
Here $W$ is transcendental over $K$. Since
$M_{n+1}=c_n W-\Delta_n$, equation \eqref{wt} gives
\begin{equation}\label{pole}
 \omega_{i,n+1}^{-1}=
 -\frac{xL W^2}{(c_n-\beta_i)(W-\tau_i)} .
\end{equation}
For positive specializations, $0<\tau_1<\cdots<\tau_n=S_n$.

\subsection{Nonadjacent pairs}
\begin{lemma}\label{res}
If $i<n$, then $\tau_i/S_k$ is nonconstant for every $1\le k\le n$.
\end{lemma}
\begin{proof}
Set $u=a_{n-1}$, $A=S_{n-1}$ and $D=\Delta_{n-1}$. Hold the variables
of smaller index fixed and positive. Then
\[
 \tau_i=\frac{D+(A+u)^2/u}{c_{n-1}+1+A/u-\beta_i}.
\]
For $k<n$ the denominator of $\tau_i/S_k$ tends to a positive constant
in this representation as $u\to\infty$, while the numerator grows like
$u$. For $k=n$, the quotient $\tau_i/(A+u)$ is strictly less than one
for $u>0$ and tends to one as $u\downarrow0$.
\end{proof}

\begin{prop}\label{nonadj}
Every component with indices $(i,n+1,p)$ and $i<n$ vanishes.
\end{prop}
\begin{proof}
Fix $i<n$ and localize $K[W]$ at $W-\tau_i$. Each $z_{k,n+1}$ has
residue $1-S_k/\tau_i$, transcendental over $\C$ by Lemma~\ref{res}
since $\C$ is algebraically closed. All coordinates of lower height lie
in $K$. Consequently every nonzero substituted coefficient satisfies
the subfield condition of Lemma~\ref{unit}.

For $n\ge3$, $xL\in K^\times$. When $n=2$, the only index under
consideration is $i=1$, and $xL=a_1/(W-S_2)$ is still a unit since
$\tau_1\ne S_2$. Thus the reciprocal in \eqref{pole} has a simple pole
for the chosen $i$ and is regular for all other indices. Lower
reciprocals are regular by \eqref{wt}. The largest exponent present
for this $i$ gives a unique minimum order, which is impossible by
Lemma~\ref{unit}.
\end{proof}

\subsection{A quadratic divisor for the adjacent pair}
At $W=\tau_n$ the coordinate $z_{n,n+1}$ reduces to zero, so the preceding
unit argument does not apply. For $n\ge3$ we instead use a divisor
in the preceding variable $u=a_{n-1}$. Keep $A,D$ as above and put
$K_0=\C(a_1,\ldots,a_{n-2})$. Then $K=K_0(u)$ and
\begin{equation}\label{G}
 G(u)=u\Delta_n=(A+u)^2+Du,\qquad
 U_n=-\frac{xL S_n^2}{\Delta_n}=-\frac{xL\,u(A+u)^2}{G(u)} .
\end{equation}

\begin{lemma}\label{quad}
For $n\ge3$, $G$ is irreducible over $K_0$, and $U_n$ has order $-1$
at $G$. For every $i<j\le n$, $\omega_{ij}^{-1}$ is regular at $G$
and $z_{ij}$ has residue transcendental over $\C$.
\end{lemma}
\begin{proof}
The discriminant of $G$ is $D(D+4A)$. To test it for squareness put
$v=a_{n-2}$, $H=S_{n-2}$, $E=\Delta_{n-2}$, and work over
$K_1=\C(a_1,\ldots,a_{n-3})$, interpreted as $\C$ if $n=3$.
Now $A=H+v$ and $D=E+(H+v)^2/v$. Hence
\[
 D(D+4A)=\frac{P(v)Q(v)}{v^2},\quad
 P(v)=(H+v)^2+Ev,\quad Q(v)=P(v)+4v(H+v).
\]
The discriminant $E(E+4H)$ of $P$ is nonzero by positivity.
Furthermore $P(0)=H^2$ and $P(-H)=-EH$ are nonzero, so $P$ and $Q$
are coprime. Every irreducible factor of $P$ occurs to order one in
the discriminant of $G$ in $K_1(v)=K_0$. This proves irreducibility.
The factor $xL$ is $a_1/u$ for $n=3$ and belongs to $K_0^\times$ for
$n>3$. All factors in the numerator of $U_n$ are therefore units at $G$.

Let $\alpha$ be the residue of $u$. Then $\alpha\notin K_0$ and
$1-S_i/(A+\alpha)$ cannot belong to $K_0$ for $i<n$, since $S_i\ne0$.
For $j<n$ the coordinates are nonconstant elements of $K_0$ by
\eqref{wt}, and reduction fixes $K_0$. Finally for $j=n$ the denominator
$M_n-\beta_i S_n$ in \eqref{wt} is a nonzero polynomial of degree at
most one in $u$, since $M_n=M_{n-1}+c_{n-1}u$. For $j<n$ it belongs
to $K_0^\times$. Neither case supplies a pole at $G$.
\end{proof}

\subsection{Removing the last height}
\begin{prop}\label{last}
If $n\ge3$, all components of height $n+1$ vanish.
\end{prop}
\begin{proof}
By Proposition~\ref{nonadj} only the adjacent pair remains at that height.
Set $z=1-S_n/W$, so $K(W)=K(z)$. Using $c_n-\beta_n=\Delta_n/S_n$
in \eqref{pole} yields
\[
 \omega_{n,n+1}^{-1}=\frac{U_n}{z(1-z)}.
\]
The relation becomes
\begin{equation}\label{adj}
 \sum_{p\ge1}U_n^p g_p(z)+C=0,\qquad
 g_p(z)=\frac{f_{n,n+1,p}(z)}{[z(1-z)]^p},
\end{equation}
where $C$ is the sum of the lower terms, algebraic over $K$.
Apply the formal derivative $\partial_z$ fixing $K$. It kills $C$ and
$U_n$. Each $\partial_z g_p$ is algebraic over $\C(z)$.
By Lemma~\ref{quad}, $U_n$ is nonconstant in $K$, hence transcendental
over $\C$. Since $z$ is transcendental over $K$, $U_n$ is transcendental
over $\C(z)$ and remains so over any algebraic extension of $\C(z)$.
Thus $\sum_p U_n^p\partial_z g_p=0$ forces each $\partial_z g_p=0$.
Lemma~\ref{formal} gives $g_p=\lambda_p\in\C$.

Return to \eqref{adj}, expanding $C$ into its original summands. In the
local ring $K_0[u]_{(G)}$ every lower coefficient satisfies Lemma~\ref{unit}
by Lemma~\ref{quad}, and every lower weight reciprocal is regular.
If any $\lambda_p$ were nonzero, the largest such $p$ would contribute
the unique lowest order $-p$. This is impossible. Injectivity of
substitution finishes the proof.
\end{proof}

Iterating Proposition~\ref{last} eliminates every height above three.
At each step the remaining terms are algebraic over the smaller tower
field, so we may restart the argument there. Proposition~\ref{nonadj}
with $n=2$ then eliminates $(1,3)$. This leaves precisely the two
candidate pairs in Theorem~\ref{A}.

\section{The first three heights}\label{bottom}
We now compute the intersection that accounts for every relation.
The functions $X,Y$ of \eqref{xy} are algebraically independent over
$\C$. Indeed, $L$ and $x$ generate $\C(a_1,a_2)$ and are algebraically
independent by Proposition~\ref{ind}. The function $Y$ is nonconstant
rational in $L$, and $X$ is transcendental over $\C(L)$. Also $L$ is
algebraic over $\C(Y)$, by $YL(L^2+3L+1)=L+1$.

Direct calculation using $X'=L^2+3L+1$ gives
\begin{equation}\label{low}
\begin{aligned}
 z_{12}&=\frac1{L+1}, &\omega_{12}^{-1}&=-X\frac{L+1}{L},\\
 z_{23}&=\frac1{1+X}, &\omega_{23}^{-1}&=-Y(1+X)^2 .
\end{aligned}
\end{equation}
Thus each term for $(1,2)$ has the form $X^r F_r$ with $F_r$
algebraic over $\C(Y)$, and each term for $(2,3)$ has the form
$Y^s H_s$ with $H_s$ algebraic over $\C(X)$. Within either pair,
different powers are independent over the indicated algebraic coefficient
field. In particular no single pair here supports a nonzero relation.

\begin{lemma}[Intersection in independent variables]\label{inter}
Suppose $X,Y$ are algebraically independent over $\C$ and
\[
 \sum_{r=1}^m X^r F_r=\sum_{s=1}^l Y^s H_s
\]
in an algebraic extension of $\C(X,Y)$, with $F_r$ algebraic over
$\C(Y)$ and $H_s$ algebraic over $\C(X)$. Then there are unique
$d_{rs}\in\C$ such that
\[
 F_r=\sum_{s=1}^l d_{rs}Y^s,\qquad H_s=\sum_{r=1}^m d_{rs}X^r.
\]
\end{lemma}
\begin{proof}
Apply $\partial_X^{m+1}$ fixing $Y$. The left side vanishes, so
$\sum_s Y^s\partial_X^{m+1}H_s=0$. Since $Y$ is transcendental over
the field of elements algebraic over $\C(X)$, each derivative is zero.
By Lemma~\ref{formal}, each $H_s$ is a polynomial in $X$ of degree at
most $m$ or is zero. The same argument with $\partial_Y^{l+1}$ makes
each $F_r$ a polynomial in $Y$ of degree at most $l$ or zero.
Comparison in $\C[X,Y]$ rules out constant terms in these polynomials
and identifies all the remaining coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
Move the $(2,3)$ terms to the other side of the relation after the
eliminations of Section~\ref{elim}. By \eqref{low} and
Lemma~\ref{inter}, the common value is a finite sum
$\sum_{r,s\ge1}d_{rs}X^rY^s$. The coefficients are real by conjugation
and uniqueness, since $X,Y$ and the common germ are real.

Conversely, \eqref{ab} and \eqref{low} give
\begin{equation}\label{monomial}
 \frac{A_{rs}(z_{12})}{\omega_{12}^{r}}=(-1)^r X^rY^s,
 \qquad
 \frac{B_{rs}(z_{23})}{\omega_{23}^{s}}=(-1)^s X^rY^s .
\end{equation}
Indeed, $1-z_{12}=L/(L+1)$ and
$z_{12}^2/[(1-z_{12})q(z_{12})]=Y$, whereas
$(1-z_{23})/z_{23}=X$. Thus every monomial with both exponents
positive occurs, and $e_{rs}\in\ker\Phi$.

The map from the kernel to the common value is injective by independence
within each pair and injectivity of substitution. It sends $e_{rs}$
to $(-1)^r X^rY^s$. These images form a basis of $XY\R[X,Y]$,
which proves both the classification and automatic rationality.
\end{proof}

\section{Polynomial independence and applications}\label{applications}
\begin{proof}[Proof of Theorem~\ref{B}]
In a nonzero finite combination $\sum_{r,s}c_{rs}e_{rs}$, fix a row
$r$ containing a nonzero coefficient and take the largest $s$ with
$c_{rs}\ne0$. At either root of $q$, the function $A_{rs}$ has a pole
of order exactly $s$, since both roots are simple and neither is zero
or one. No other term in the $(1,2,r)$ slot can cancel this pole.
Thus this slot has poles at both roots. In particular, regularity
at just one root in the $(1,2)$ slots suffices to exclude a relation.
The polynomial assertion follows immediately. Here we test a rational function
identity, so the chosen root need not belong to the range of $z_{12}$.
Independence on $I$ follows by restricting any putative relation to a germ.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{C}]
More generally, if the allowed exponents for $(1,2)$ and $(2,3)$
are finite sets $R$ and $S$, respectively, the common value must
involve only monomials with $(r,s)\in R\times S$ by
Lemma~\ref{inter}. Conversely every such index is available by
\eqref{monomial}. Taking an absent pair to have empty exponent set
gives dimension $|R||S|$. The polynomial formula counts the independent
functions of Theorem~\ref{B}.
\end{proof}

\subsection{The quadratic spaces and their extensions}
For each pair and exponent define
\[
 V_{ij,p}=\omega_{ij}^{-p}\R[z_{ij}],\qquad
 V_{ij,p}^{(m)}=\operatorname{span}_{\R}
 \{\omega_{ij}^{-p}z_{ij}^k:0\le k\le m\}.
\]
Theorem~\ref{B} says that $\sum_{i<j,p\ge1} V_{ij,p}$ is an internal
direct sum. In particular the original three-dimensional spaces
$V_{ij,2}^{(2)}$ form a direct sum of dimension $3\binom N2$ up to
height $N$. For heights one through three this gives nine independent
functions. Allowing rational coefficients at exponent two instead
produces exactly the one-dimensional kernel generated by squaring the two sides of \eqref{example}.

\begin{cor}[Two simultaneous algebraic representations]\label{D}
Let $v$ be a nowhere-zero smooth real function on $I$. At a fixed $x_0$
consider the pairs $i<j$ for which
\begin{equation}\label{v}
 v^2\omega_{ij}^2=f_{ij}(z_{ij})\quad\text{as germs at }x_0,
 \qquad f_{ij}\in\Alg_{b_{ij}}.
\end{equation}
At most two pairs qualify. Exactly two qualify if and only if, near $x_0$,
\begin{equation}\label{special}
 v(x)=C\,\frac{x(1+\log x)^2}{(\log x)^2+3\log x+1},
 \qquad C\in\R\setminus\{0\}.
\end{equation}
They are $(1,2)$ and $(2,3)$. If the coefficients in \eqref{v} are
required to be polynomials of arbitrary degree, at most one pair qualifies.
\end{cor}
\begin{proof}
Two representations of $v^2$ give a nonzero relation supported at
exponent two. Theorem~\ref{A} and Corollary~\ref{C} force the indicated
pairs and a scalar multiple of $e_{22}$. By \eqref{monomial} we have
$v^2=c X^2Y^2$ with $c>0$. Continuity fixes the sign of $v$ locally,
and $XY=x(L+1)^2/(L^2+3L+1)$. Conversely \eqref{special} gives the
two coefficients $C^2 A_{22}$ and $C^2 B_{22}$. The polynomial
assertion follows from Theorem~\ref{B}.
\end{proof}

If the same two pairs satisfy \eqref{v} locally at every point of $I$,
then $v/(XY)$ is locally constant, hence constant on $I$. For
\eqref{special}, $A_{22}=t^4/q(t)^2$ has poles and
$B_{22}=t^2(1-t)^2$ has degree four. Neither satisfies the quadratic
criterion. In fact no pair can then satisfy that criterion, since a
third algebraic representation is impossible. Thus the two simultaneous
representations do not yield two exceptional Lie algebras in the sense
of \cite{Kato}.

\section{Positive rational exponents}\label{rationalpowers}
For $p\in\mathbb Q_{>0}$ choose the positive real branch and define
\[
 \Psi(f)=\sum_{i<j,\ p\in\mathbb Q_{>0}}
 f_{ij,p}(z_{ij})\,(-\omega_{ij})^{-p}.
\]
The coefficient fields and finite support convention are as in
\eqref{map}. On integer slots, $\Psi$ differs from $\Phi$ by the
diagonal change $f_{ij,p}\mapsto(-1)^p f_{ij,p}$.
For $r,s\in\mathbb Q_{>0}$ use \eqref{ab} with positive real powers on
$0<t<1$. Since $q(t)>0$ there, both functions are analytic and algebraic.
Write $\varepsilon_{rs}$ for the vector with entries $A_{rs}$ at
$(1,2,r)$ and $-B_{rs}$ at $(2,3,s)$ and zero elsewhere.

\begin{main}[Rational exponents]\label{E}
With $\Psi_{\rm rat}$ denoting the restriction to rational coefficient
functions, one has
\begin{equation}\label{rationalbasis}
 \ker\Psi=\bigoplus_{r,s\in\mathbb Q_{>0}}\R\varepsilon_{rs},
 \qquad
 \ker\Psi_{\rm rat}=\bigoplus_{r,s\in\mathbb Z_{>0}}\R\varepsilon_{rs}.
\end{equation}
The common values of the first two adjacent pairs for algebraic
coefficients have basis $X^rY^s$ for $r,s\in\mathbb Q_{>0}$.
Polynomial coefficients still give a trivial kernel.
\end{main}

For example, $\varepsilon_{1/2,1/2}$ has coefficients
$t/\sqrt{q(t)}$ and $-\sqrt{t(1-t)}$. Its common value is
$\sqrt{XY}$. Thus automatic rationality in Theorem~\ref{A} depends
on the integer exponent hypothesis.

\begin{lemma}[Comparison of fractional orders]\label{fraction}
In Lemma~\ref{unit}, replace the rational multipliers $b_\nu$ by
nonzero elements $b_\nu$ with $b_\nu^d\in K(t)$ for a common positive
integer $d$. The same conclusion holds with orders
$d^{-1}\operatorname{ord}_\pi(b_\nu^d)$.
\end{lemma}
\begin{proof}
In an algebraic closure choose $\rho^d=\pi$ and put
$m_\nu=\operatorname{ord}_\pi(b_\nu^d)$. The $d$th power of
$b_\nu\rho^{-m_\nu}$ is a unit of $R$. Thus this element and its inverse
are integral over $R$. Adjoin them and $\rho$ to the integral algebra
in the proof of Lemma~\ref{unit}. The resulting algebra is still integral
over $R$, and $\rho$ cannot be a unit since $\pi$ cannot be one.
Divide by $\rho^{\min m_\nu}$ and reduce modulo $\rho$. A unique
minimum again leaves a unit in a nonzero quotient.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{E}]
Choose a common denominator $d$ for the exponents in the given relation.
All roots of positive functions below are the germs selected by positivity.
Thus for positive germs $a,b$ we have $(ab)^{1/d}=a^{1/d}b^{1/d}$.
All weight multipliers have $d$th powers in the tower field. We compare
their orders by Lemma~\ref{fraction}, keeping the substituted coefficients
as the separate factors $h_\nu$ of Lemma~\ref{unit}.

\smallskip\noindent\term{Elimination.}
At $W=\tau_i$ for $i<n$, the multiplier $(-\omega_{i,n+1})^{-p}$
has order $-p$ in Lemma~\ref{fraction}. The other pairs have
nonnegative orders, and their coordinate residues are unchanged.
Proposition~\ref{nonadj} therefore applies, including when $n=2$.

For $n\ge3$ put $V=-U_n>0$, using \eqref{G}. The adjacent equation is
\[
 \sum_p (V^{1/d})^{dp} g_p(z)+C=0,\qquad
 g_p(z)=f_{n,n+1,p}(z)[z(1-z)]^{-p}.
\]
Each $g_p$ is algebraic over $\C(z)$, and both $C$ and $V^{1/d}$ are
algebraic over $K$. Thus $\partial_z$ kills the latter two elements.
By Lemma~\ref{quad}, $V$ has a pole at $G$ and is transcendental
over $\C$. Since $z$ is transcendental over $K$ and $V\in K$, $V$ and
$z$ are algebraically independent. Hence $V^{1/d}$ is transcendental
over the field generated over $\C(z)$ by the $\partial_z g_p$, which
are algebraic over $\C(z)$ by Lemma~\ref{formal}. Differentiating the
adjacent equation now gives a polynomial in $V^{1/d}$ with distinct
degrees $dp$. Each $\partial_z g_p$ vanishes, so each $g_p$ is constant.

Expand $C$ into its original terms before applying Lemma~\ref{fraction}
at $G$. By Lemma~\ref{quad} their multipliers have nonnegative orders
and their coordinate residues are transcendental over $\C$. In contrast,
$V^p$ has order $-p$. A largest exponent with nonzero constant $g_p$
would give a unique minimum, which eliminates the adjacent pair.
Descent leaves only $(1,2)$ and $(2,3)$.

\smallskip\noindent\term{Intersection.}
The variables $X_0=X^{1/d}$ and $Y_0=Y^{1/d}$ are algebraically
independent since their $d$th powers are. By \eqref{low} the two sides
are sums of $X_0^{dr}$ times elements algebraic over $\C(Y_0)$ and
$Y_0^{ds}$ times elements algebraic over $\C(X_0)$, respectively.
Lemma~\ref{inter} applies with zero coefficients at missing powers.
The monomials in the common value are exactly the allowed products,
since direct substitution gives
\[
 A_{rs}(z_{12})(-\omega_{12})^{-r}
 = X^rY^s
 = B_{rs}(z_{23})(-\omega_{23})^{-s}.
\]
Independence within each pair and reality follow as in Theorem~\ref{A}.
Every finite subfamily admits a common denominator, proving the first
equality in \eqref{rationalbasis} and the assertion about common values.

\smallskip\noindent\term{Rational coefficients.}
Suppose all coefficients are rational functions. For a nonzero row
of the expansion just obtained, write its $(1,2,r)$ entry as
\[
 F(t)=\sum_s c_s\,t^{2s}(1-t)^{r-s}q(t)^{-s}.
\]
Let $s_*$ be the largest index with $c_{s_*}\ne0$. Work in a common
extension of $\C(t)$ containing these germs. Since $dr,ds$ are integers,
\[
 A_{rs}^d=t^{2ds}(1-t)^{dr-ds}q(t)^{-ds}\in\C(t).
\]
For either simple root $\xi$ of $q$, the orders of $A_{rs}$ in the
sense of Lemma~\ref{fraction} at $t-\xi$ and $t-1$ are respectively
$-s$ and $r-s$. Indeed, $\xi\notin\{0,1\}$ and $q(1)=1$.
At both divisors the minimum among the summands occurs only at $s_*$.

Apply Lemma~\ref{fraction} to $\sum_s c_s A_{rs}-F=0$, using the
nonzero constants as the $h_\nu$. The first minimum already excludes
$F=0$. At each divisor the order of $F$ must equal the minimum among
the summands, since a strictly smaller or larger order would leave a
unique minimum in the full relation. Thus
\[
 \operatorname{ord}_{t-\xi}F=-s_*,\qquad
 \operatorname{ord}_{t-1}F=r-s_* .
\]
Both orders are integers because $F$ is rational. It follows that $s_*$
and $r$ are integers. Subtract the rational term $c_{s_*}A_{r s_*}$
and repeat on the shorter sum. Every nonzero entry in the expansion
therefore has integer indices. Conversely all integer indices give
rational entries. The polynomial claim follows from Theorem~\ref{B}
by the diagonal change of signs.
\end{proof}

\section{Beyond algebraic coefficients}\label{log}
The classification changes even at exponent one if we allow a single
logarithm of a rational function in each coordinate. Put
\[
 \ell_1(t)=\frac{1-t}{t}+\log\frac{1-t}{t^2},
 \qquad
 \ell_2(t)=\log\frac{1-t}{t}\qquad(0<t<1).
\]
From \eqref{low} we get
\[
 \ell_1(z_{12})=L+\log(L(L+1))=\log X=\ell_2(z_{23}).
\]
Thus for every integer $k\ge0$,
\begin{equation}\label{logs}
 \frac{A_{11}(z_{12})\,\ell_1(z_{12})^k}{\omega_{12}}
 =\frac{B_{11}(z_{23})\,\ell_2(z_{23})^k}{\omega_{23}}
 =-XY(\log X)^k.
\end{equation}
Already $k=1$ produces a relation outside Theorem~\ref{A}.
Indeed, continuing $\ell_2$ around zero adds $-2\pi\mathrm i$ on
each turn, giving infinitely many branches, whereas a nonzero
polynomial equation in the function has only finitely many values at
a generic base point. The same argument applies to any nonconstant
polynomial in $\ell_2$. Hence the relations for $k\ge1$ are linearly
independent even modulo the algebraic kernel, by inspecting their
$(2,3,1)$ entries. With the two indicated logarithms adjoined in their
respective slots, the kernel is already infinite-dimensional at fixed
exponent one.

\begin{prop}[The two logarithmic fields at exponent one]\label{logfield}
Restrict to $(1,2)$ and $(2,3)$ at exponent one with coefficient
fields $\R(t,\ell_1(t))$ and $\R(t,\ell_2(t))$, respectively.
Their common values are precisely $XY\R(\log X)$.
\end{prop}
\begin{proof}
Set $Z=\log X$ and denote the two images by $I_1,I_2$. By
\eqref{example}, division by $-XY$ replaces a coefficient in the first
slot by its quotient by $A_{11}$ and one in the second by its quotient
by $B_{11}$, before substitution. These are bijections of the respective
coefficient fields. Since $L=(1-z_{12})/z_{12}$ and $X=(1-z_{23})/z_{23}$,
the two substitutions therefore give
\[
 (-XY)^{-1}I_1=\R(L,Z),\qquad (-XY)^{-1}I_2=\R(X,Z).
\]

We first justify treating $L,X,Z$ as independent variables.
By Section~\ref{bottom}, $L,X$ are algebraically independent over $\C$.
In the complex local coordinate $L$ near $L_0=\log x_0>0$,
$X=e^L L(L+1)$ has simple zeros at $0,-1$. Take a loop based at $L_0$
in $\C\setminus\{0,-1\}$ with winding numbers one about $0$ and zero
about $-1$. Along the loop $X$ never vanishes, and
\[
 \frac{\mathrm d X}{X}
 =\left(1+\frac1L+\frac1{L+1}\right)\mathrm dL .
\]
Thus each traversal fixes $L,X$ and adds $2\pi\mathrm i$ to the germ
$Z$. If a nonzero polynomial over $\C(L,X)$ annihilated $Z$, we could
clear denominators to obtain a nonzero polynomial over $\C[L,X]$.
Continuation of that identity would give the same polynomial infinitely
many distinct roots $Z+2k\pi\mathrm i$ in the field of meromorphic germs
at $L_0$. This proves algebraic independence.

Now use the formal derivative $\partial_L$ fixing $X,Z$. It kills
$\R(X,Z)$ and has kernel $\R(Z)$ on $\R(Z)(L)$. Indeed, for a nonzero
reduced fraction $P/Q$ in $L$ over $\R(Z)$, vanishing derivative gives
$P'Q=PQ'$. Coprimality implies $P\mid P'$ and $Q\mid Q'$, forcing
both polynomials to be constant in $L$ in characteristic zero.
Since both fields contain $\R(Z)$, their intersection is precisely
$\R(Z)$. Multiplying by $-XY$ yields the claimed space.
\end{proof}

At exponent one, the common values for these two pairs thus expand
from the line $XY\R$ of Theorem~\ref{A} to $XY\R(\log X)$.
The choice of logarithms matters here. The proposition leaves open the
classification for larger fields generated by logarithms of arbitrary
rational functions. For unrestricted analytic coefficients, every
analytic germ $h(x)$ has a representation at every pair and exponent:
take $f=(h\,\omega_{ij}^p)\circ z_{ij}^{-1}$ locally.

For context, Fazoli and Pereira \cite{Fazoli} study Liouvillian
extensions for germs of abelian relations of codimension-one webs on
complex projective manifolds. Our equation concerns weighted functions
along a one-dimensional tower curve. The example \eqref{logs} uses
only the explicit coordinate identities and does not require a web
structure on that curve.

\section*{AI use disclosure}
The author selected the research questions and directed the investigation.
OpenAI's ChatGPT proposed and formulated the main results, developed most
of the proofs and drafted most of the text. It also assisted with literature
searches, calculations, proof checks, revision and typesetting. Anthropic's Claude reviewed the first draft,
identified the exponent-one presentation issue, and suggested the
rational-exponent extension, the logarithmic example, the strengthened
regularity criterion and related references. Claude also reviewed the
third draft, including the proofs of Theorem~\ref{E} and
Proposition~\ref{logfield}, and suggested editorial revisions.
Claude reviewed the fourth draft for clarity and typesetting.
The author read the manuscript and checked its presentation. At the
time of submission, no part of the mathematical contribution is claimed
to have been both checked and understood by a human. The AI reviews
and computational checks do not establish correctness. No formal
verification is claimed. The author takes responsibility for submitting
this work and for the accuracy of this disclosure.

\noindent{\small\href{https://github.com/etsuokato/kneser-tetration/tree/v1.1.0}{Source and citation files (GitHub release v1.1.0)}
\quad\textperiodcentered\quad
\href{https://creativecommons.org/licenses/by/4.0/}{\textcopyright\ 2026 Etsuo Kato, CC BY 4.0}}

\end{document}